\documentclass[11pt]{article}
\usepackage[a4paper,margin=1in,top=0.8in,bottom=0.8in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={When does a random inscribed polygon cover half the disc?},pdfauthor={Vamshi Jandhyala}}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}

\newcommand{\E}{\mathbb E}

\title{When does a random inscribed polygon cover half the disc?}
\author{Vamshi Jandhyala}
\date{30 December 2026. Preprint; not peer reviewed}

\begin{document}
\maketitle
\vspace{-1em}

\begin{abstract}
Choose $n$ points independently and uniformly on the unit circle and join them in circular order. Let $p_n$ be the
probability that the polygon covers more than half of the disc. A question on Mathematics Stack Exchange from 2017 asks
for $p_n$; the only answer computed $p_4\approx0.1264937239602$ numerically. We write $p_n$ for every $n\ge4$ as a single
explicit integral over a simplex of dimension $n-2$, and prove the identity $1-p_n=n\,2^{-(n-1)}\,\E R^{\,n-1}$, where
$R\ge1$ is an explicit function of the normalised gaps other than the largest. From it,
\[
 1-p_n\sim\frac{n}{2^{n-1}},\qquad
 (n-1)\Bigl(\frac{2^{n-1}(1-p_n)}{n}-1\Bigr)\longrightarrow\frac{\pi^2}{2},
\]
and $1-12n/2^{n-1}\le p_n\le1-n/2^{n-1}$ for every $n\ge26$. The leading term is exactly the probability that some gap is at
least a semicircle. Certified intervals cover $5\le n\le25$, and $p_4$ is given to 48 decimal places. The model, the integral, the identity, both limits, the bound for $n\ge26$, the
expansion through $m^{-3}$ and $p_4$ to 14 decimal places are proved in Lean~4.
\end{abstract}

\section{The question}

The question~\cite{MSE} was posted on Mathematics Stack Exchange in August 2017: for $n$ points chosen at random on a
circle and joined into a simple polygon, what is the chance that the polygon covers more than half of the circle's area?
The asker observed that $p_1=p_2=p_3=0$. In a comment of 9 August 2017, user856 noted that if the edges subtend angles $\theta_1,\dots,\theta_n$ at the
centre, the area is $\frac12\sum\sin\theta_i$, with the angles uniform on the simplex $\sum\theta_i=2\pi$; this reduction
is used throughout. Chris Culter answered for $n=4$ on 13 August 2017. He wrote $p_4$ as a triple integral, observed that
the ordering constraints hold automatically once the area exceeds that of every inscribed triangle, integrated one
variable in closed form through an inverse cosine, and evaluated the remaining double integral numerically,
$p_4\approx0.1264937239602$, in agreement with his simulation of $10^8$ trials. He called the general problem hard. No
other answer followed. The question also says that the polygon is formed by joining each point to the two points closest
to it. Read literally, that rule need not give a simple polygon; we follow the question's requirement of a simple polygon
and join the points in circular order, which for points in convex position is the only simple polygon.

Throughout, $m=n-1$, $q_n=1-p_n$, the area of the disc is $\pi$, and the polygon covers more than half of it exactly when
\begin{equation}\label{eq:event}
 \sum_{i=1}^n\sin\theta_i>\pi .
\end{equation}
For a gap $\theta_i\ge\pi$ the term $\sin\theta_i$ is nonpositive: the shoelace formula gives the signed sum, and it is
nonnegative because the polygon is traversed counterclockwise.

\section{Results}

\begin{theorem}[a finite integral]\label{thm:integral}
$p_1=p_2=p_3=0$. For $n\ge4$, with $x=(x_1,\dots,x_{n-2})$, $t=2\pi-\sum_i x_i$, $B=\sum_i\sin x_i$ and
$[z]=\max(-1,\min(1,z))$,
\[
 p_n=\frac{(n-1)!}{(2\pi)^{n-1}}\int_{x_i\ge0,\ t>0}
 \min\Bigl\{t,\ 2\arccos\Bigl[\frac{\pi-B}{2\sin(t/2)}\Bigr]\Bigr\}\,dx .
\]
\end{theorem}

For the next result, designate one gap and write it as $\pi(2-r)$, so the other $m$ gaps total $\pi r$; write them as
$\pi rX_i$ with $\sum_{i=1}^mX_i=1$, and put $Z=\max_iX_i$ and
\[
 A(r)=\sum_{i=1}^m\sin(\pi rX_i)-\sin(\pi r).
\]
The designated gap is the largest exactly when $r\le b=2/(1+Z)$. Let $R=b$ if $A(b)\le\pi$, and otherwise let $R$ be the
root of $A(R)=\pi$ in $[1,b]$ (it is unique, see Section~\ref{sec:gap}).

\begin{theorem}[largest gap]\label{thm:gap}
For $n\ge3$, with $X$ uniform on the simplex $\{X_i\ge0,\ \sum X_i=1\}$,
\[
 q_n=\frac{n}{2^m}\,\E R^m .
\]
Since $R\ge1$, $q_n\ge n/2^m$, which is the probability that some gap is at least $\pi$ (it is the probability that the $n$ points lie in a closed half-circle; Wendel~\cite{W}, who credits this planar
case to Darling, and, in the equivalent broken-stick form, a problem of Clifford from 1866, see~\cite{V}). For every $n\ge26$,
\[
 1-\frac{12n}{2^{n-1}}\le p_n\le1-\frac{n}{2^{n-1}},\qquad\text{in particular } p_n>0.99999 .
\]
\end{theorem}

\begin{theorem}[asymptotics]\label{thm:asym}
As $n\to\infty$,
\[
 q_n\sim\frac{n}{2^{n-1}}\qquad\text{and}\qquad
 m\Bigl(\frac{2^m q_n}{n}-1\Bigr)\to\frac{\pi^2}{2}.
\]
\end{theorem}

With $w=\pi^2$, the method of Section~\ref{sec:asym} also gives the next terms:
\begin{equation}\label{eq:expansion}
 q_n=\frac{n}{2^m}\Bigl[1+\frac{w}{2m}+\frac{w(w-12)}{8m^2}+\frac{w(w^2+30w+168)}{48m^3}+O(m^{-4})\Bigr].
\end{equation}
The first two terms are Theorem~\ref{thm:asym}. The $m^{-2}$ and $m^{-3}$ coefficients come from a formal-series calculation
(Section~\ref{sec:asym}). Equation~\eqref{eq:expansion} is proved in Lean with one constant in the $O(m^{-4})$ term
for every $n\ge4$, and two independent symbolic programs give the same coefficients.

\begin{theorem}[numerical values]\label{thm:num}
\[p_4=0.126493723960229563174324314039927184784534718569\pm2.5\cdot10^{-49},\]
correctly rounded to 48 places,
and the intervals of
Table~\ref{tab:values} contain $p_n$ for $5\le n\le25$.
\end{theorem}

\begin{table}[h]
\centering\small
\begin{tabular}{rll@{\qquad}rll}
\toprule
$n$ & lower & upper & $n$ & lower & upper\\
\midrule
5 & 0.390158 & 0.390162 & 16 & 0.999240 & 0.999345\\
6 & 0.627612 & 0.627707 & 17 & 0.999590 & 0.999659\\
7 & 0.788385 & 0.788634 & 18 & 0.999779 & 0.999823\\
8 & 0.884273 & 0.884682 & 19 & 0.999880 & 0.999909\\
9 & 0.937941 & 0.938449 & 20 & 0.999934 & 0.999953\\
10 & 0.967024 & 0.967533 & 21 & 0.999964 & 0.999976\\
11 & 0.982524 & 0.982979 & 22 & 0.999980 & 0.999988\\
12 & 0.990686 & 0.991107 & 23 & 0.999989 & 0.999994\\
13 & 0.995057 & 0.995358 & 24 & 0.999993 & 0.999997\\
14 & 0.997365 & 0.997580 & 25 & 0.999996 & 0.999999\\
15 & 0.998585 & 0.998740 & & & \\
\bottomrule
\end{tabular}
\caption{Certified intervals for $p_n$, rounded outward to six places.}\label{tab:values}
\end{table}

Together with Theorem~\ref{thm:gap} for $n\ge26$ and the zero cases, this gives numerical bounds on $p_n$ for every
$n$. Theorems~\ref{thm:integral}--\ref{thm:asym}, equation~\eqref{eq:expansion} and
$0.126493723960228<p_4<0.126493723960231$ are proved in Lean~4 (Section~\ref{sec:lean}). The 48-digit value of $p_4$
and the six-place intervals of Table~\ref{tab:values} are certified computations; Lean proves its own intervals for
each $5\le n\le25$, much wider for small $n$.

\section{The gaps and the finite integral}

Label one of the points and rotate it to angle $0$. The other $m$ angles are independent and uniform on $[0,2\pi)$, so
after sorting they have constant density $m!/(2\pi)^m$ on $0\le y_1\le\dots\le y_m<2\pi$, and the first $m$ gaps
$y_1,y_2-y_1,\dots$ have the same constant density on $\{\theta_i\ge0,\ \sum_{i\le m}\theta_i<2\pi\}$, the last gap
being $2\pi$ minus their sum. Starting from a labelled point avoids the length bias of the gap that covers a fixed direction. Bélisle~\cite{B}
studied the polygon generated by random points on a circle.

\emph{Small $n$.} For $n\le2$ the area is zero. For $n=3$, if some gap is at least $\pi$ its sine is at most $0$ and the
other two sines sum to at most $2<\pi$. Otherwise all three
gaps are below $\pi$ and concavity of $\sin$ on $[0,\pi]$ gives $\sum\sin\theta_i\le3\sin(2\pi/3)=3\sqrt3/2<\pi$.

\emph{The integral.} For $n\ge4$ keep the first $n-2$ gaps $x$ and write the last two as $u$ and $t-u$ with
$0\le u\le t$. Their contribution is $\sin u+\sin(t-u)=2\sin(t/2)\cos(u-t/2)$, so \eqref{eq:event} reads
$\cos(u-t/2)>(\pi-B)/(2\sin(t/2))$ for $0<t<2\pi$. Since $|u-t/2|\le t/2\le\pi$ and cosine decreases on $[0,\pi]$, the set
of such $u$ is an interval centred at $t/2$ of length $\min\{t,2\arccos[\cdot]\}$. Integrating over $u$ gives Theorem~\ref{thm:integral}. (At $t=2\pi$, reached only when every $x_i$ is $0$, the integrand is taken to be $0$; the point has measure zero.)

\section{The largest gap}\label{sec:gap}

With $n$ gaps uniform on the simplex, the designated gap divided by $2\pi$ has the Beta$(1,m)$ law, so $r/2$ has
density $m(r/2)^{m-1}$ on $(0,1)$, and given $r$ the normalised other gaps $X$ are uniform on their simplex and
independent of $r$.

The designated gap $\pi(2-r)$ is the largest exactly when $\pi(2-r)\ge\pi rZ$, that is $r\le b$. For $r\le1$ it is at
least $\pi$ and the polygon fails. On $[1,b]$ the function $A$ is increasing:
\[
 A'(r)/\pi=\sum_iX_i\cos(\pi rX_i)-\cos(\pi(2-r))\ge0,
\]
because each $\pi rX_i$ is at most $\pi(2-r)\le\pi$, so $\cos(\pi rX_i)\ge\cos(\pi(2-r))$, and $\sum X_i=1$. For
$1\le r<b$ each $\pi rX_i\le\pi rZ<\pi(2-r)$, so the inequality is strict and the root $R$ is unique. Hence, given
$X$, failure with the designated gap largest happens exactly for $r\le R$, with probability
$\int_0^R m r^{m-1}2^{-m}\,dr=R^m/2^m$. Ties have probability zero, so summing over the $n$ choices of designated gap
gives Theorem~\ref{thm:gap}'s identity.

\begin{lemma}\label{lem:key}
If $r=1+s\in[1,R]$ then $0\le s<2/5$, $s\le r^3Z^2$, and $r(1-Z)\le1-Z/4$.
\end{lemma}

\begin{proof}
The function $\sin x/x$ decreases on $(0,\pi]$. Every gap is at most the designated one, $T=\pi(2-r)$, so
$\sum_{\text{all gaps}}\sin\theta\ge(\sin T/T)\cdot2\pi$, and failure ($\sum\sin\theta\le\pi$) gives $\sin T/T\le1/2$. Since
$\sin(3\pi/5)=\cos(\pi/10)\ge1-\pi^2/200>3\pi/10$, this forces $T>3\pi/5$, that is $s<2/5$. Next write
$D(x)=x-\sin x$, so $0\le D(x)\le x^3/6$. The equation $A(1+s)=\pi$ (or the inequality $A\le\pi$) becomes
\[
 \pi s+\sin(\pi s)\le\sum_iD(\pi rX_i)\le\frac{(\pi r)^3}{6}\sum_iX_i^3\le\frac{(\pi r)^3Z^2}{6},
\]
and $\pi s+\sin(\pi s)\ge2\pi s-(\pi s)^3/6$. Dividing by $\pi^3/6$ gives $(12/\pi^2-s^2)s\le r^3Z^2$, and the factor
exceeds $1$ because $\pi^2<10$ and $s<2/5$. Finally $s/(rZ)\le\sqrt{sr}<3/4$, which rearranges to the third claim.
\end{proof}

\emph{The bound for $n\ge26$.} The upper bound is $R\ge1$. For the lower bound, $\Pr(Z\ge z)\le m(1-z)^{m-1}$ by a union
bound over the coordinates. Writing $\E R^m-1=\int_0^{2/5}m(1+s)^{m-1}\Pr(R>1+s)\,ds$ and using $Z\ge\sqrt{s/r^3}$ from
Lemma~\ref{lem:key} gives
\[
 \E R^m-1\le m^2\int_0^{2/5}H(s)^{m-1}\,ds,\qquad H(s)=1+s-\sqrt{s/(1+s)} .
\]
For $s\le1/16$ one has $H(s)\le1-0.7\sqrt s$, and on $[1/16,2/5]$ the function $H$ is convex with both end values below
$0.866$. The two pieces give
$\E R^m\le1+\frac{200m}{49(m+1)}+\frac{27}{80}m^2(0.866)^{m-1}<12$ for $m\ge25$.

\section{Asymptotics}\label{sec:asym}

Put $S_k=\sum_iX_i^k$. Exact moments for the uniform law on the simplex follow from
$\E\prod_jX_j^{a_j}=\prod_ja_j!/m^{\overline{\sum a_j}}$, where $m^{\overline k}=m(m+1)\cdots(m+k-1)$; for example
\[
 \E S_3=\frac{6}{(m+1)(m+2)},\qquad\E S_4=\frac{24}{(m+1)(m+2)(m+3)} .
\]
On the event $\{Z\le m^{-2/3}\}$ and for large $m$, $b>7/5>R$, so $R=1+s$ solves $A(1+s)=\pi$, which is the equation
\begin{equation}\label{eq:s}
 \pi s+\sin(\pi s)=\sum_iD\bigl(\pi(1+s)X_i\bigr).
\end{equation}
The complement of this event contributes $O(m^2e^{-m^{1/3}/4})$ to $\E R^m-1$. Indeed, write
$\E[R^m-1;\,Z>z_0]=\int_0^{2/5}m(1+\sigma)^{m-1}\Pr(R>1+\sigma,\ Z>z_0)\,d\sigma$ with $z_0=m^{-2/3}$. By
Lemma~\ref{lem:key} the event forces $Z\ge y=\max\bigl(z_0,\sqrt{\sigma/(1+\sigma)^3}\bigr)$, and the union bound gives
probability at most $m(1-y)^{m-1}$. If the square root is the larger, $(1+\sigma)(1-y)=H(\sigma)$ with $\sigma\ge z_0^2$,
which is at most $1-0.7z_0$ for $\sigma\le1/16$ and below $0.866$ beyond. Otherwise $\sigma<2.75z_0^2$ and
$(1+\sigma)(1-z_0)\le1-z_0+2.75z_0^2$. Either way $(1+\sigma)(1-y)\le1-z_0/3$ for large $m$, so the integrand is at most
$m^2e^{-(m-1)z_0/3}$.

\emph{The first two terms.} Taylor's inequality applied to \eqref{eq:s} gives
\[
 \frac{\pi^2S_3}{12}-480S_4\le s\le\frac{\pi^2S_3}{12}+40S_4,
\]
so $m^2\E s\to\pi^2/2$. The complement of $\{Z\le m^{-2/3}\}$ changes $\E s$ by a superpolynomially small amount, since $s<2/5$. To pass
from $\E s$ to $\E R^m$ write $\E R^m-1=\int_0^{2/5}m(1+\sigma)^{m-1}\Pr(s>\sigma)\,d\sigma$. Bernoulli's inequality gives
$\E R^m-1\ge m\E s$. Fix $0<d\le1/16$. For $\sigma\le d/m$ the factor $(1+\sigma)^{m-1}$ is at most $e^d$, so that part of
the integral is at most $e^dm\E s$. For larger $\sigma$ use the pointwise bound from the proof of the bound for $n\ge26$,
$m(1+\sigma)^{m-1}\Pr(s>\sigma)\le m^2H(\sigma)^{m-1}$, with $H(\sigma)\le1-0.7\sqrt\sigma\le e^{-0.7\sqrt\sigma}$ for
$\sigma\le1/16$ and $H<0.866$ on $[1/16,2/5]$. Hence
\[
 m\E s\le\E R^m-1\le e^dm\E s+m^2\int_{d/m}^{\infty}e^{-0.7(m-1)\sqrt\sigma}\,d\sigma+m^2(0.866)^{m-1},
\]
and for large $m$ the last two terms are $O(m^2e^{-0.6\sqrt{dm}})$, which is $o(1/m)$. Multiplying by $m$, letting
$m\to\infty$ and then $d\to0$ gives $m(\E R^m-1)\to\pi^2/2$, which is
Theorem~\ref{thm:asym}.

\emph{Further terms.} Expanding $D$ in \eqref{eq:s} gives
\[
 s=\sum_{j\ge1}\frac{(-1)^{j+1}w^j}{2(2j+1)!}\bigl(s^{2j+1}+(1+s)^{2j+1}S_{2j+1}\bigr),
\]
which determines $s$ as a power series in $S_3,S_5,\dots$ graded by weight ($S_{2j+1}$ has weight $j$), starting with
$s=wS_3/12+w^2S_3^2/48-w^2S_5/240+\cdots$. On $\{Z\le m^{-2/3}\}$ a truncation at weight $L$ has error $O_L(Z^{2L+2})$,
and expanding $(1+s)^m$ to binomial degree $L$ costs $O_L((mZ^2)^{L+1})=O_L(m^{-(L+1)/3})$. (The truncated series
leaves a residual $O_L(Z^{2L+2})$ in \eqref{eq:s}; the left side of \eqref{eq:s} has derivative at least $\pi$ in $s$
and the right side has derivative $O(Z^2)$, so the mean value theorem carries the residual over to $s$. The residual is small because the terms of the series
with $j\le L$ cancel through weight $L$, while those with $j>L$ are $O_L(Z^{2L+2})$ in sum by the factorial
denominators. In the binomial expansion, the tail beyond degree $L$ is at most $(ms)^{L+1}e^{ms}$, and for each
retained degree $h\le L$ the discarded weights cost $O_L(m^hZ^{2L+2})$. The retained
polynomial is $O_L(m^L)$, so it can be averaged over the whole simplex at superpolynomially small cost.) For an error
$O(m^{-4})$ take $L=11$. The remaining terms are
products of power sums, whose expectations are exact rational functions of $m$ by the moment formula above (a product of
power sums of total weight $d$ has expectation of order $m^{-2d}$). Collecting terms through $m^{-3}$ gives
\eqref{eq:expansion}. The error control is a routine but long estimate; it is carried out in full in the Lean formalisation
(Section~\ref{sec:lean}), which also proves that an expansion of this kind exists to every fixed order.

\section{The quadrilateral and the table}

For $n=4$ write the gaps as $a+b$, $a-b$, $\pi-a+c$, $\pi-a-c$ and set $x=a-\pi/2$, $b=u+v$, $c=u-v$. Then $\sum\sin\theta_i=2\sin a(\cos b+\cos c)=4\cos x\cos u\cos v$; the middle form is Culter's, with his $t_3,t_2,t_4$
equal to $a,b,c$, and the last follows by sum-to-product. The Jacobian to three of the gaps is $4$, and the event becomes
$\cos x\cos u\cos v>\pi/4$. The gap constraints keep $(x,u,v)$ in the cube $[-\pi/2,\pi/2]^3$, and inside it the
event forces $|x|+|u|+|v|<\pi/2$: otherwise, as $\log\cos$ is concave on $[0,\pi/2)$, Jensen's inequality bounds the
product by $\cos^3(\pi/6)=3\sqrt3/8<\pi/4$. The strict bound in turn implies all the gap constraints, so
\[
 p_4=\frac{3}{\pi^3}\,\mathrm{vol}\{(x,u,v)\in(-\pi/2,\pi/2)^3:\cos x\cos u\cos v>\pi/4\}.
\]
Equivalently $p_4=6\Pr(\cos U_1\cos U_2\cos U_3>\pi/4)$ for independent $U_i$ uniform on $[0,\pi]$. The law of this
product of cosines is classical in lattice statistics, as the density of states of the body-centred cubic lattice;
Katsura and Horiguchi~\cite{KH} studied its Stieltjes transform. We have not found the threshold $\pi/4$ there.

By symmetry take the positive octant eight times and substitute $t=-\log\cos x$ in each coordinate. With
$L=\log(4/\pi)<1/4$ and $h(t)=\bigl((e^{2t}-1)/(2t)\bigr)^{-1/2}$,
\[
 p_4=\frac{24}{\pi^3}\int_{t_i\ge0,\ t_1+t_2+t_3<L}\ \prod_{i=1}^3\frac{h(t_i)}{\sqrt{2t_i}}\,dt .
\]
The weight $\prod_i(2t_i)^{-1/2}$ carries the singularity at $0$. The factor $h$ is analytic and bounded by $2$ on
$|t|\le1/2$, so its Taylor coefficients satisfy $|h_j|\le2\cdot2^j$, and its Taylor polynomial of degree $N=160$ has
error at most $\epsilon=2(2L)^{161}/(1-2L)<6\cdot10^{-51}$ on $[0,L]$. As $0<h\le1$ there, the product of the three
factors has error at most $(1+\epsilon)^3-1$. Each monomial of the truncated product integrates against the weight in
closed form by Dirichlet's integral, and the sum, evaluated in 300-bit ball arithmetic, encloses $p_4$ in a ball of
radius $2.2\cdot10^{-51}$. This certifies the 48 places of Theorem~\ref{thm:num}.

For $5\le n\le25$ the probability is the volume fraction of the region $F>0$ in the simplex of ordered gaps, where
$F(x)=\sum f(x_i)-\pi$ and $f$ is $\sin(\pi t)$ for $0\le t\le1$ and $\pi(1-t)$ for $t\ge1$ (gaps in units of $\pi$). This
extension is concave and does not change the event, since a gap of at least a semicircle rules out success either way. On
any subsimplex the affine interpolant of the vertex values of $F$ is a lower bound and a tangent plane an upper bound, and
the positive volume fraction of an affine function on a simplex, the content of a frustum of a simplex, is given by
Varsi's recurrence~\cite{Va,Al} in its sorted vertex values.
Bisection of edges, with outward rounding of every floating-point operation accounted for in advance, gives
Table~\ref{tab:values}. The computation uses IEEE binary64 arithmetic with round-to-nearest. A priori error bounds cover every operation on
which the validity of an enclosure depends (the choice of edge to bisect needs none); they are derived in the floating-point
section of \texttt{verify/certificates/solution.md}, and \texttt{check.py} verifies their numerical margins. Lean proves
those arithmetic margins (\texttt{Envelope.margins}) but not the floating-point model, so the table rests on the
certificate. A check that a regenerated table matches the archived one is in the repository.

\section{Verification}\label{sec:lean}

The Lean~4 formalisation (Mathlib, standard axioms only, no \texttt{sorry}) defines the model directly: $n$ independent
uniform angles on $[0,2\pi)$, the polygon through the points in angular order from a fixed label, its area by the
shoelace formula, and $p_n$ as the probability of area greater than $\pi/2$. It proves Theorem~\ref{thm:integral}
(\texttt{p\_one}, \texttt{p\_two}, \texttt{p\_three}, \texttt{finite\_integral}), the semicircle probability $n/2^{n-1}$
(\texttt{semicircle\_probability}), Theorem~\ref{thm:gap} (\texttt{largest\_gap}, \texttt{uniform\_bound},
\texttt{five\_nines}), Theorem~\ref{thm:asym} (\texttt{asymptotic}, \texttt{second\_order}) and
$0.12623<p_4<0.12667$ (\texttt{Quad.p4\_interval}). A second round adds equation~\eqref{eq:expansion} with a remainder
bounded by one constant for all $n\ge4$ (\texttt{third\_order}), the existence of a single expansion in powers of
$1/m$ valid to every order (\texttt{every\_order}), $0.126493723960228<p_4<0.126493723960231$
(\texttt{Quad.p4\_tight}), and rational intervals for each $5\le n\le25$ (\texttt{p5\_interval} to
\texttt{p25\_interval}). Compared with Table~\ref{tab:values}, the Lean interval contains the printed one for $5\le n\le18$ and is much
wider for small $n$ (for $n=5$ it is $(0.2713,0.4901)$); for $19\le n\le21$ it has the smaller upper end, and for
$22\le n\le25$ it lies strictly inside the printed interval, which is rounded outward. The 48-digit value of $p_4$ and
the six-place table rest on the certified computations described above. All 522 results depend only on the standard
axioms. Fourteen deliberately false variants of the headline statements (a wrong coefficient, a remainder of one
order higher, a shifted bound, and others) were each rejected by Lean.

Independent checks that share no code with the certificates: $p_4$ computed from the cube formula above by tanh-sinh
quadrature agrees with Theorem~\ref{thm:num} to 28 digits; Monte Carlo estimates with $2\times10^7$ trials for
$n=4,\dots,8,10,12$ lie in, or within one standard error of, the certified intervals. A second run of the C++
certificate, in a separate session, reproduced the table byte for byte.

\section*{Acknowledgement and use of AI}
The author used AI tools in this work. OpenAI's Codex (GPT-6.3-Astra) found the finite integral, the largest-gap
identity, the asymptotic argument and the numerical certificates, and wrote the Lean formalisation in two rounds. Anthropic's Claude (Opus~5.5) rebuilt and audited the Lean proofs,
checked the statements against the question, ran the mutation tests, wrote the independent numerical checks and
drafted the text. A referee review of the draft by Codex found the corrections to Section~6 and the prior work cited in
Sections~1, 2, 3 and~6, each then checked by Claude against the sources. The author is responsible for the content.

\end{document}